\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=142mm,textheight=218mm,centering,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\definecolor{ink}{RGB}{27,51,79}
\definecolor{sea}{RGB}{0,96,92}
\definecolor{snow}{RGB}{231,243,241}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={Spin counterexamples to the doubling conjecture and reflections on a fixed four-manifold},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Positive scalar curvature and four-dimensional topology},
bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CP}{\mathbb {CP}}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{S^2\times S^2}
\newcommand{\DD}{\mathcal D}
\newcommand{\PP}{\mathcal P}
\newcommand{\bd}{\partial}
\newcommand{\bj}{\mathbin{\natural}}
\newcommand{\tor}{\operatorname{Tor}}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\scal}{\operatorname{Scal}}

\newcommand{\jj}{\mathbf j}
\newcommand{\aaA}{\mathbf a}
\newcommand{\bpos}{b^+}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Spin counterexamples to the doubling conjecture and reflections on a fixed four-manifold\par}
\medskip
{\small January 1, 2027}
\end{center}
\begin{abstract}
The Rosenberg--Weinberger doubling conjecture for positive scalar curvature asks whether positivity on a double suffices for positivity with mean-convex boundary on the half. Liu disproved the conjecture in dimension four. We give a negative answer even for simply connected spin halves with any prescribed number $r\ge2$ of boundary components.

For every sufficiently large $m$, the connected sum of $r-1$ copies of $S^1\times S^3$ and $m$ copies of $S^2\times S^2$ supports infinitely many pairwise topologically nonconjugate smooth reflections with these halves. The closed manifold admits positive scalar curvature. None of the reflections preserves any such metric. Infinitely many of them can be chosen in a single topological isotopy class with the integral homology of each fixed component unchanged.

We construct disjoint positive-square surfaces with simply connected exterior in a spin hypersurface. Liu's separation argument obstructs the boundary metric. Boundary connected sums change the double in two controlled ways. Drilling determines its stabilization and distributes first Betti numbers among the fixed components. Mazur manifolds then vary the prime decompositions at fixed homology and fixed ambient diffeomorphism type.
\end{abstract}
\smallskip
{\small\noindent\textbf{2020 Mathematics Subject Classification.}
53C21, 57K40, 57S17, 49Q05.\par
\smallskip\noindent\textbf{Keywords.} Scalar curvature, mean-convex boundary, symplectic four-manifold, stable diffeomorphism, involution.\par}
\clearpage
\tableofcontents

\section[The doubling problem]{The doubling problem and the main results}
\label{sec:main}

Let $W$ be a compact connected oriented smooth four-manifold with nonempty boundary. Form the smooth oriented double
\[
 \DD W=W\cup_{\mathrm{id}}(-W)
\]
by using opposite signed collar parameters at the seam. The diffeomorphism $\rho_W$ that interchanges the two copies fixes precisely $\bd W$. We call an involution obtained in this way, up to smooth conjugacy, a \emph{reflection}. We write the two metric existence conditions as follows.
\begin{align*}
 \PP(W)&:\quad \exists g\ \text{on } W,\qquad
 \scal_g>0,\quad H_{\bd W,g}\ge0,\\
 \PP_{\rm cl}(M)&:\quad \exists h\ \text{on a closed }M,\qquad
 \scal_h>0.
\end{align*}
Mean curvature is the trace with respect to the outward normal, positive on round balls. Positivity of scalar curvature includes the boundary. Section~\ref{sec:barrier} recalls why strict and weak mean convexity give the same existence condition.

Rosenberg and Weinberger asked whether $\PP(W)$ is equivalent to $\PP_{\rm cl}(\DD W)$ \cite[Conjecture 7.1]{RW}. The doubling construction gives the forward implication \cite{GLboundary,BH}. The converse is a question about a \emph{specified} decomposition. A metric on the closed manifold may have no relation to its seam. Indeed, an invariant metric would make that seam totally geodesic, while the given positive metric need not even make it minimal.

\paragraph{The statement being answered.}
In the ProofAtlas ranking dated January 1, 2027, release 36, status revision 13, this is problem \textbf{419}, \emph{Doubling Conjecture for Positive Scalar Curvature} \cite{Atlas}. Its quantifier ranges over compact manifolds with boundary. It imposes neither a lower bound of five on the dimension nor connectedness of the boundary. The rank is attached to that edition. The underlying question is the one in \cite{RW,Frenck}. The list's status entry is older than Liu's counterexamples \cite{Liu}. Those examples already give the negative answer. Our purpose is to locate the failure in the spin category and to distinguish the resulting involutions on one closed manifold.

\subsection{Fixed ambient manifold}

Use $\N=\{0,1,\ldots\}$. Write $H=\HH$, and set
\[
 M_{r,m}=\left(\mathop{\#}^{r-1}(S^1\times S^3)\right)
 \#\left(\mathop{\#}^{m}H\right).
\]
Zero summands contribute the connected sum unit. An isotopy below is a path of self-homeomorphisms. It need not run through involutions. Topological conjugacy means conjugacy by an arbitrary homeomorphism, with no orientation condition.

\begin{thm}[Reflections on a fixed spin manifold]\label{th:many}
For each integer $r\ge2$ there exists an integer $c_r\ge0$ such that for each $m\ge c_r$ the following statements hold.
\begin{enumerate}
\item The manifold $M_{r,m}$ admits a metric of positive scalar curvature.
\item It has infinitely many pairwise topologically nonconjugate smooth reflections. Each fixed set has exactly $r$ connected components. Each closed half is simply connected and spin and fails $\PP$. In particular none of these reflections preserves a positive-scalar-curvature metric.
\item The infinite family may be chosen so that all the reflections agree off a ball and are topologically isotopic. Their halves are homotopy equivalent. Component by component, the integral homology groups of their fixed sets are isomorphic.
\end{enumerate}
\end{thm}

Here a closed half means the closure of one component of the complement of the fixed set. In particular, it is a manifold with boundary. The third assertion compares the underlying maps. Conjugating an involution would carry its fixed set homeomorphically to the other fixed set. We will exhibit a difference between those sets which is invisible to the indicated isotopy and homology data.

\begin{cor}[Spin failure of doubling]\label{cor:negative}
For every $r\ge2$ there is a simply connected spin four-manifold $W$ with $r$ boundary components for which
\[
 \PP_{\rm cl}(\DD W)\quad\text{holds and}\quad \PP(W)\quad\text{fails}.
\]
This disproves the implication from double to half in the unrestricted question, also with strict mean convexity.
\end{cor}

\begin{proof}
Choose any $m\ge c_r$ and take a half from Theorem~\ref{th:many}. The fixed set is its full boundary. A strictly mean-convex metric would satisfy the weak inequality as well.
\end{proof}

\subsection{How many different homology lists occur?}

For a reflection with fixed components $Y_1,\ldots,Y_r$ record the unordered collection
\[
 \big\{\,\big(|\tor H_1(Y_i;\Z)|,\,b_1(Y_i)\big)\,:\,1\le i\le r\,\big\}.
\]
Multiplicity is retained. In our examples the first coordinate labels a component even if it moves under a putative conjugacy.

\begin{thm}[Distinguishable boundary data]\label{th:labels}
Fix $r\ge2$. There are integers $g_1,\ldots,g_r\ge0$ and $m_0,a\ge0$ with $c_r=m_0+a$ such that the following is true. For every $m\ge c_r$ and every weak composition
\[
 j_1+\cdots+j_r=m-m_0,\qquad j_i\in\N,
\]
infinitely many reflections as in Theorem~\ref{th:many} have list
\begin{equation}\label{eq:data}
 \big\{\,(2i,2g_i+j_i)\,:\,1\le i\le r\,\big\}.
\end{equation}
In particular at least $\binom{m-m_0+r-1}{r-1}$ different lists occur. Within each list the reflections can be distinguished by the prime decompositions of their fixed components.
\end{thm}

The stabilization constant $a$ comes from smooth stable classification. Our proof does not give an effective smallest value for it. A distinction between $m_0$ and $a$ is useful. The first is a Betti number determined before using classification. The second bounds how much stabilization suffices to reach a standard connected sum. Once this threshold has been reached, infinitely many involutions require no further stabilization.

\subsection{Where dimension four enters}

Carlotto and Li's three-dimensional results give a positive answer in the orientable case \cite{CL}. In dimensions at least five Frenck's Theorem A treats spin and totally nonspin manifolds under splitting and additional dimension or index hypotheses \cite{Frenck}. These distinctions have a direct bearing on our examples. For a simply connected half $W$ the quotient of each boundary fundamental group by the kernel of its map into $\pi_1W$ is trivial. The resulting injection into $\pi_1 W$ splits. The dimension hypothesis in the higher-dimensional theorem is essential even with this strong simplification of the group data.

Liu's Theorem A \cite{Liu} constructs totally nonspin counterexamples for arbitrary finitely presented fundamental group with the boundary restrictions stated there. For the trivial group his theorem allows two or more components. It provides control of Brieskorn boundaries and of finite covers which is different from the control sought here. Our halves have vanishing second Stiefel--Whitney class. We preserve it by using embedded surfaces in a spin ambient space and by stabilizing at the boundary. Blowing up the interior would introduce an odd sphere.

There is a second context for the question, namely the distinction between ordinary and invariant positive scalar curvature. Equivariant construction theorems depend on the action and the isotropy data \cite{Hanke}. For a reflection, an obstruction can come from the orbit space, which is the half itself. We will see that even fixing the homeomorphism isotopy class of the map leaves many distinct actions with obstructed orbit spaces.

\subsection{Organization of the construction}

We first work in a closed simply connected symplectic $X$. The complement of some disjoint caps will be denoted by $V$. Two requirements compete. Each cap must contain a positive-square class, so that a positive-scalar-curvature separator cannot split them apart. At the same time the complement should be simply connected. A collection of immersed dual spheres will kill all meridians without requiring any embedded dual spheres.

After constructing $V$ we keep the positive classes in the caps throughout. We make two types of changes at individual boundary components. Their effects are summarized below. In the last column $Y$ is the affected component, and $B$ is a fixed contractible Mazur manifold.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Change of half & Change of double & New component\\
\midrule
$W\bj(S^2\times D^2)$ & $\DD W\#H$ & $Y\#(S^1\times S^2)$\\
$W\bj B$ & $\DD W$ & $Y\#\bd B$\\
\bottomrule
\end{tabular}
\end{center}
The first row allows a closed-manifold classification theorem to be used without sacrificing the curvature obstruction. The second allows one to change a fixed set without changing the double. The crucial geometric check is that both changes can be made inside the original symplectic ambient manifold with the positive classes intact.

\section[The curvature obstruction]{The obstruction in a compact ambient space}
\label{sec:barrier}

For a compact oriented four-manifold $A$ with boundary, $\bpos(A)$ denotes the maximal dimension of a positive-definite subspace of the real intersection form on $H_2(A;\R)$. The form may have a radical. One closed oriented surface of strictly positive normal Euler number in $\inte A$ gives $\bpos(A)>0$. No symplectic structure on the surface is required.

\begin{prop}[Compact case of Liu's obstruction]\label{prop:ob}
Let $X$ be a closed simply connected symplectic four-manifold with its symplectic orientation and $\bpos(X)>1$. Suppose $C_1,\ldots,C_r$ are disjoint compact connected smooth four-dimensional submanifolds with connected nonempty boundaries. Suppose that
\[
 W=X\setminus\bigcup_{i=1}^r\inte C_i
\]
is connected, $r\ge2$, and each of $C_1,C_2$ contains a closed oriented surface of positive square in its interior. Then $\PP(W)$ fails.
\end{prop}

This follows from Liu \cite[Proposition 2.3]{Liu} with the identity covering. The ambient embedding condition there holds because $X$ itself is closed symplectic. We give the argument in this compact setting to make explicit the role of the boundary components, the orientation of the curvature inequality and the effect of changing the caps. We use the symplectic splitting theorem as an input.

\subsection{Pushing a minimizing cycle into the interior}

Assume $\PP(W)$ and write $g$ for the metric. Choose a smooth function $f$ which agrees near each boundary component with the negative of the inward distance. Cut it off inside disjoint normal collars. With $\nu$ the outward unit normal, $\bd_\nu f=1$ along the boundary. For $g_s=e^{2sf}g$ the mean curvature is
\begin{equation}\label{eq:mean}
 H_{g_s}=e^{-sf}(H_g+3s\,\bd_\nu f).
\end{equation}
Indeed, the new unit normal is $e^{-sf}\nu$, and on tangential vectors the second fundamental form changes to $e^{sf}(\mathrm{II}_g+s(\bd_\nu f)g_{\bd W})$. Tracing gives \eqref{eq:mean}. The scalar curvature changes continuously in the $C^2$ topology on this compact manifold. We may therefore assume $H_g>0$ on every component after taking a small positive $s$.

Take an inward parallel copy $Y$ of $\bd C_1$, oriented as a component of $\bd W$. Choose a smooth proper arc $\gamma$ in $W$ from $\bd C_1$ to $\bd C_2$ which is radial near the ends and misses the collars elsewhere. The absolute value of the intersection pairing is
\[
 \big|[Y]\cdot[\gamma]\big|=1,\qquad
 [Y]\in H_3(W;\Z),\quad [\gamma]\in H_1(W,\bd W;\Z).
\]
This uses the absolute class of the parallel copy. Its relative class would be zero. The distinction determines whether the minimization can lose the separator.

\begin{lem}\label{lem:min}
The class $[Y]$ has a mass-minimizing integral representative whose support is a finite disjoint union of smooth connected closed two-sided stable minimal hypersurfaces in $\inte W$.
\end{lem}

\begin{proof}
In a collar write $g=dt^2+h_t$, with $t$ increasing inward. If $J(t,y)$ is the volume density of $h_t$ relative to $h_0$, then
\[
 \bd_t\log J(t,y)=\tfrac12\operatorname{tr}_{h_t}(\bd_t h_t)
 =-H_t(y),
\]
where $H_t$ uses the normal $-\bd_t$. Compactness gives a common $\delta>0$ on all collars such that $H_t>0$ for $0\le t\le 2\delta$.

On the collars replace $t$ by $\max(t,\delta)$ and elsewhere use the identity. This Lipschitz map $P$ is homotopic to the identity. Below $\delta$ its derivative kills the normal direction. For any three-plane there its three-dimensional Jacobian is bounded above by
\[
 \frac{J(\delta,y)}{J(t,y)}<1.
\]
Indeed, the derivative factors through orthogonal projection to the tangent space of the slice and the identity between the two slice metrics. Only the full three-dimensional volume ratio of the latter is needed. Individual principal curvatures can have either sign. On the portion of a rectifiable three-current lying in the slice $t=\delta$ its approximate tangent plane agrees with the slice tangent plane almost everywhere. There the tangential derivative of $P$ is the identity.

Consequently the mass infimum over integral cycles in the class agrees with the infimum over those supported in the compact set outside the open $\delta$-collars. Push forward a minimizing sequence by $P$. Work in a smooth extension of the metric to a neighborhood of this smaller compact set. Integral-current compactness and lower semicontinuity \cite{FF,Federer,Simon} give an integral cycle $T$ there with at most the limiting mass.

For completeness, the class is preserved even if one uses only weak convergence of this subsequence. Poincar\'e--Lefschetz duality identifies $H_3(W;\Z)$ with $H^1(W,\bd W;\Z)$, a torsion-free group by the universal coefficient theorem and $H_0(W,\bd W;\Z)=0$. Integrals of closed three-forms determine the real homology class and converge because the supports lie in a common compact subset of the interior. One can extend the forms using a cutoff equal to one there. The comparison of current and singular homology on smooth manifolds \cite{FF,Federer} thus identifies the integral class of $T$ with $[Y]$.

A competitor differing by the boundary of a compactly supported integral four-current in an interior ball represents the same class. Thus $T$ is locally area minimizing. The regularity theorem for minimizing integral hypersurfaces \cite{SchoenSimon,Federer,Simon} has no singular set in hypersurface dimension three. The local description as a smooth sheet of constant positive integer multiplicity, with orientation, makes each component two-sided in the oriented ambient space. Compactness and the local sheet description give finitely many components. Variations supported near a single component preserve the class, so its second variation of area is nonnegative.
\end{proof}

\subsection{Selecting a separating component}

Write $T=\sum_\lambda n_\lambda[S_\lambda]$ with $n_\lambda>0$. A small transverse perturbation of the interior of the arc gives
\[
 \sum_\lambda n_\lambda([S_\lambda]\cdot[\gamma])=\pm1.
\]
Pick $S=S_\lambda$ with nonzero pairing. Since $X$ is simply connected, a connected closed two-sided hypersurface in $X$ separates. Otherwise a short normal interval could be closed by a path in its complement to give a loop intersecting it once, impossible by $H_1(X;\Z)=0$. There are exactly two sides since the hypersurface is connected and two-sided. A path with both endpoints on one side has zero algebraic crossing number. Therefore the endpoints of $\gamma$ lie on opposite sides of $S$.

The caps are connected and disjoint from $S$. The first two are consequently on opposite sides in $X$. Let $X_1,X_2$ be the closures of those sides, ordered so $C_i\subset X_i$ for $i=1,2$. Normal Euler numbers of the surfaces in the caps are unchanged by the passage to $X_i$. We have obtained
\begin{equation}\label{eq:split}
 X=X_1\cup_S X_2,\qquad \bpos(X_1)>0,\quad \bpos(X_2)>0 .
\end{equation}
The proof uses neither the location of the other caps nor their fundamental groups. We make the stronger choice of a positive surface in every cap so the pair can be chosen freely.

\subsection{The metric on the separator}

Take a global unit normal $\eta$ along $S$. If $A$ is its second fundamental form, the second variation formula gives, for every smooth real $z$ on $S$,
\[
 \int_S |\nabla z|^2\ge
 \int_S\big(\operatorname{Ric}_g(\eta,\eta)+|A|^2\big)z^2 .
\]
We write $R_S$ for scalar curvature of the induced metric. Minimality and the Gauss equation give
\[
 R_S=\scal_g-2\operatorname{Ric}_g(\eta,\eta)-|A|^2 .
\]
Eliminating the Ricci term yields
\begin{equation}\label{eq:conf}
 \int_S(2|\nabla z|^2+R_S z^2)
 \ \ge\ \int_S(\scal_g+|A|^2)z^2 .
\end{equation}
The right side dominates a positive multiple of $\int_S z^2$. The three-dimensional conformal Laplacian is $-8\Delta_S+R_S$, with $\Delta_S=\operatorname{div}\nabla$. Increasing the coefficient $2$ to $8$ preserves the lower bound. Its first eigenfunction $u$ can be chosen strictly positive. The scalar curvature of $u^4 g|_S$ is $u^{-5}(-8\Delta_S+R_S)u>0$. This is the stable hypersurface argument of Schoen and Yau \cite{SY}.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:ob}]
A closed connected oriented three-manifold admitting positive scalar curvature is a connected sum of spherical space forms and copies of $S^1\times S^2$, allowing $S^3$ \cite{GLopen,MT,Marques}. In particular $S$ has exactly the type excluded in \eqref{eq:split} by Baykur and Friedl \cite[Lemma 15]{BF}. Their lemma assumes a closed symplectic four-manifold with $\bpos>1$ and positive index on both sides. All these hypotheses have been checked. This contradiction proves the proposition.
\end{proof}

\begin{rem}[The gauge-theoretic input]
The splitting lemma uses the vanishing of the image term in monopole Floer homology for a positive-scalar-curvature separator and the gluing theorem when both sides have positive index \cite{KM}. The resulting vanishing is incompatible with the symplectic nonvanishing theorem \cite{Taubes}. Here $H^2(X;\Z)$ has no torsion by simple connectivity, so no ambiguity from torsion shifts of the canonical class occurs. We invoke the proved splitting lemma directly.
\end{rem}

\section[Positive classes]{Positive classes with independent duals}
\label{sec:classes}

We now choose $X$. This choice will remain fixed once $r$ is fixed. It is convenient to allow labels other than the consecutive even integers in \eqref{eq:data}. Let $q_1,\ldots,q_r$ be any positive integers. We will obtain disjoint surfaces of squares $2q_i$ and then specialize to $q_i=i$.

\subsection{An explicit ambient family}

Let $X_d\subset\CP^3$ be the Fermat surface
\[
 z_0^d+z_1^d+z_2^d+z_3^d=0
\]
of even degree $d\ge4$. The partial derivatives have no common projective zero. The hyperplane theorem, applied to a smooth ample divisor, gives $\pi_1(X_d)=0$ \cite{GH}. The restricted Fubini--Study form makes $X_d$ symplectic with its complex orientation. Put $h=c_1(\mathcal O(1)|_{X_d})$. The normal line bundle is $\mathcal O(d)|_{X_d}$. The Euler sequence and the tangent-normal exact sequence give
\begin{align*}
 c(TX_d)&=(1+h)^4(1+dh)^{-1},\\
 c_1(TX_d)&=(4-d)h,\\
 c_2(TX_d)&=(d^2-4d+6)h^2,\qquad
 \langle h^2,[X_d]\rangle=d .
\end{align*}
Thus $w_2(TX_d)=0$ \cite{MS}. The Euler characteristic and signature, using $p_1=c_1^2-2c_2$ and the signature theorem \cite{Hirz}, are
\begin{equation}\label{eq:invariants}
 \chi(X_d)=d(d^2-4d+6),\qquad
 \sigma(X_d)=\frac{d(4-d^2)}{3}.
\end{equation}
Since $b_1=b_3=0$, the positive and negative indices are
\[
 b^\pm(X_d)=\tfrac12(\chi(X_d)-2\pm\sigma(X_d)).
\]
Both tend to infinity. In particular $b^+=(d^3-6d^2+11d-3)/3$. For $d=4$ the two indices are $3$ and $19$, sufficient for either two or three caps.

\subsection{Hyperbolic planes in the lattice}

Fix $d$ with both indices at least $r$. By Poincar\'e duality and the universal coefficient theorem $H_2(X_d;\Z)$ is free, with unimodular form. The Wu formula and $w_2=0$ give evenness. The classification of indefinite unimodular forms \cite{MilHus,GS} writes this even form as a sum of hyperbolic planes and copies of the definite $E_8$ form of one sign. The number of hyperbolic planes is the smaller index.

Choose orthogonal planes with respective bases $e_i,f_i$ satisfying
\[
 e_i^2=f_i^2=0,\qquad e_i\cdot f_i=1,\qquad 1\le i\le r .
\]
Put $x_i=e_i+q_i f_i$. Then
\begin{equation}\label{eq:classes}
 x_i\cdot x_k=2q_i\delta_{ik},\qquad x_i\cdot f_k=\delta_{ik}.
\end{equation}
The determinant of the form on the $x_i$ alone is $\prod_i2q_i$. Despite that determinant, their span is a primitive sublattice. In each plane the ordered pair $(x_i,f_i)$ is obtained by a unimodular shear from $(e_i,f_i)$. In particular the integral intersection map to $\Z^r$ with coordinates pairing against $x_i$ is onto.

This last property suggests that the complement will have zero first homology. Simple connectivity is stronger. Meridians which vanish in the abelianization may still normally generate a nontrivial perfect group. The next section uses geometric intersections with representatives of $f_i$ to deal with the fundamental group itself.

\begin{rem}
Distinct positive multiples of a hyperplane section have positive mutual intersection, and a nonprimitive multiple has no integral dual. The lattice construction makes the two requirements in \eqref{eq:classes} simultaneous. No holomorphic representative of $x_i$ is needed.
\end{rem}

\section[Dual spheres]{Disjoint surfaces and immersed dual spheres}
\label{sec:dual}

The geometric step works without a symplectic form. The cost of disjoining surfaces will be genus. There is no restriction on that cost in the construction.

\begin{prop}\label{prop:dual}
Let $X$ be a closed oriented smooth simply connected four-manifold. Let $x_i,f_i\in H_2(X;\Z)$, $1\le i\le r$, satisfy $x_i\cdot x_k=0$ for $i\ne k$ and $x_i\cdot f_k=\delta_{ik}$. There are pairwise disjoint connected embedded closed oriented surfaces $\Sigma_i$ representing $x_i$ and immersed spheres $T_k$ representing $f_k$ such that $T_k$ meets $\Sigma_k$ transversely at one point and misses every other $\Sigma_i$. The common exterior of the surfaces is simply connected.
\end{prop}

\subsection{Tubing along a sheet}

We recall the precise local modification we will use. Take an embedded oriented surface $A$ meeting an oriented sheet $B$ transversely in two points of opposite sign. Assume the points are joined on $B$ by an embedded arc whose interior is disjoint from $A$. The sheet must have an embedded neighborhood of the arc, missing every other sheet designated to be avoided. Only this neighborhood of $B$ will enter the modification.

Straighten $A$ at the endpoints to small normal disks of $B$, using transverse coordinates. Trivialize the oriented normal disk bundle of $B$ over the arc. A solid tube $D^2\times[0,1]$ in this bundle meets $A$ in its end disks. Delete their interiors and substitute the annulus $S^1\times[0,1]$. The two disk orientations coming from $A$ agree with the two end orientations of a choice of orientation of the solid tube precisely because the intersection signs are opposite. The difference of the old and new oriented chains is a boundary. Rounding the corners makes the replacement smooth.

The annulus avoids the zero section. Compactness away from the two straightened neighborhoods lets us choose the radius small enough to avoid the rest of $A$ and the prescribed other sheets. In the endpoint charts this follows directly from the normal disk description. Therefore the result is embedded and has removed just the two designated intersections. Its class and hence its normal Euler number are unchanged. When $A$ is connected its genus increases by one. We use the usual general position and tubular neighborhood theorems \cite{Hirsch,GS} throughout.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,scale=.92]
\fill[snow](-.2,-.13) rectangle (4.9,.13);
\draw[sea,very thick](-.2,0)--(4.9,0);
\draw[ink,thick](.9,-.9)--(.9,.9) (3.8,-.9)--(3.8,.9);
\fill[ink](.9,0) circle(2pt) (3.8,0) circle(2pt);
\node[above] at (.9,.91) {$+$};
\node[above] at (3.8,.91) {$-$};
\draw[->,thick] (5.1,0)--(6.4,0);
\begin{scope}[xshift=7cm]
\fill[snow](-.2,-.13) rectangle (4.9,.13);
\draw[sea,very thick](-.2,0)--(4.9,0);
\draw[ink,thick,rounded corners=3pt](.9,.9)--(.9,.39)--(3.8,.39)--(3.8,.9);
\draw[ink,thick,rounded corners=3pt](.9,-.9)--(.9,-.39)--(3.8,-.39)--(3.8,-.9);
\end{scope}
\end{tikzpicture}
\caption{A longitudinal section of the solid tube. The horizontal line is the chosen arc on the guiding sheet. The two parallel replacement segments are sections of a single annulus.}
\label{fig:tube}
\end{figure}

\subsection{Two rounds of disjoining}

\begin{proof}[Proof of Proposition~\ref{prop:dual}]
Take for each $i$ a complex line bundle with first Chern class Poincar\'e dual to $x_i$. The zero set of a transverse smooth section represents $x_i$ with its induced orientation \cite{MS}. It is nonempty by pairing with $f_i$. Join its components by oriented tubes along arcs with interiors disjoint from the surfaces. These tubes preserve the total class. Make all representatives transverse to one another without triple points. Here transversality of arcs against two-dimensional sheets in dimension four allows the interiors of the joining arcs to miss the sheets.

First fix a pair of distinct embedded surfaces. Algebraic intersection zero gives equal numbers of positive and negative intersection points. Pair two opposite signs. On the second surface join the pair by an embedded arc avoiding all other intersection points. A connected surface with finitely many points removed is path connected, and the arc can be taken simple. Apply the preceding operation to the first surface. Repeating, with a new arc chosen at each stage, eliminates all intersections of the pair. It creates none with any third surface. The total number of pairwise intersection points drops by two each time, so this procedure terminates with a disjoint collection.

By the Hurewicz theorem \cite{Hatcher} there are sphere maps representing the $f_k$. Smooth general position gives immersed representatives with transverse double points. Indeed the rank-deficient one-jets of maps from dimension two to dimension four have codimension at least three. Multijet transversality makes all the double points isolated and avoids triple points as well as coincidences of double points with the embedded surfaces \cite{Hirsch,GG}.

For the second round, always modify $\Sigma_i$, never $T_k$. The signs of their intersections sum to $\delta_{ik}$. To remove a pair of opposite signs, work on the parameter sphere of $T_k$. Avoid the finite set of preimages of its double points and of all other intersections when choosing the joining arc. Its image has an embedded sheet neighborhood. Local injectivity gives such neighborhoods along the arc, and the avoidance of double points together with compactness excludes other branches. The tubing operation applies there. This preserves disjointness of the embedded surfaces and does not alter any other intersection count. Termination leaves the claimed geometric duality. The $T_k$ need not be disjoint from themselves or one another.

Finally let $U=X\setminus\bigcup_i\Sigma_i$. It is connected by general position. A loop in $U$ bounds a mapped disk in $X$. Make the disk transverse to the surfaces relative to its boundary. Deleting small disks around the inverse images of intersection points shows that the original loop is a product of conjugates of meridians and their inverses. Meridians at different points of a connected surface are freely homotopic with compatible orientations, by the normal circle bundle along a path. Puncturing $T_i$ at its unique intersection gives a nullhomotopy in $U$ of a meridian of $\Sigma_i$. An immersed disk suffices here. Thus $\pi_1 U=1$. Radial retraction in punctured disjoint tubular neighborhoods retracts $U$ onto the exterior, proving the last assertion.
\end{proof}

\section[Exterior topology]{The exterior and its boundary labels}
\label{sec:exterior}

Apply Proposition~\ref{prop:dual} to \eqref{eq:classes}. Write $g_i$ for the final genus of $\Sigma_i$. Let $C_i$ be the closed oriented normal disk bundle, $Y_i=\bd C_i$ and
\[
 V=X_d\setminus\bigcup_i\inte C_i.
\]
The orientations of $Y_i$ as boundary of the cap and boundary of the exterior differ. We will use orientation-independent invariants of $Y_i$. The tangent bundle of the codimension-zero submanifold $V$ is the restriction of that of $X_d$. In particular $V$ is spin. Its fundamental group is trivial and $\PP(V)$ fails by Proposition~\ref{prop:ob}.

\subsection{Integral homology of the seam}

The bundle $Y_i\to\Sigma_i$ has Euler number $2q_i$ in a compatible orientation. The pair consisting of the disk bundle and its boundary gives the homology Gysin sequence via the integral Thom isomorphism \cite{MS,Hatcher}. In the usual description by the Euler class \cite{BT}, its relevant part is
\[
 H_2(\Sigma_i;\Z)\xrightarrow{\ \cap e\ }H_0(\Sigma_i;\Z)
 \longrightarrow H_1(Y_i;\Z)\longrightarrow H_1(\Sigma_i;\Z)
 \longrightarrow 0 .
\]
The first arrow is multiplication by $2q_i$. The last group before zero is free. Thus
\begin{equation}\label{eq:seamhom}
 H_1(Y_i;\Z)\cong\Z^{2g_i}\oplus\Z/(2q_i),\qquad
 H_2(Y_i;\Z)\cong\Z^{2g_i},
\end{equation}
where the second equality uses three-dimensional duality. In particular the order of the fiber in first homology can be read without a choice of fibration. The value also survives a reversal of orientation.

\subsection{Homology inside the exterior}

The same disk bundles measure the Betti number needed later. Set $G=\sum_i g_i$ and $\Lambda=H_2(X_d;\Z)$. In the next calculation all homology is integral. Excision and the Thom isomorphism identify
\[
 H_\ell(X_d,V)\ \cong\ \bigoplus_i H_{\ell-2}(\Sigma_i).
\]
The map from $H_4(X_d)$ to $H_4(X_d,V)$ sends the oriented fundamental class to the tuple of fundamental classes. Since $H_3(X_d)=0$, this gives
\[
 H_3(V)\cong\Z^r/\langle(1,\ldots,1)\rangle\cong\Z^{r-1}.
\]
The next part of the sequence reads
\begin{equation}\label{eq:exseq}
 0\longrightarrow\Z^{2G}\longrightarrow H_2(V)
 \longrightarrow\Lambda\xrightarrow{\ I\ }\Z^r\longrightarrow0 ,
\end{equation}
with $I(v)=(v\cdot x_i)_i$. Surjectivity follows from the $f_i$. Thus $H_2(V)$ is free and
\begin{equation}\label{eq:m0}
 m_0=b_2(V)=b_2(X_d)-r+2G .
\end{equation}
As a check, additivity of Euler characteristic across the odd-dimensional seams gives $\chi(V)=\chi(X_d)-2r+2G$. Substituting $b_3(V)=r-1$ recovers \eqref{eq:m0}.

\begin{prop}\label{prop:lattice}
The radical of the intersection form on $H_2(V)$ is the first term $\Z^{2G}$ in \eqref{eq:exseq}. On the quotient the integral lattice is the orthogonal sum of the lines of square $-2q_i$ and the unused summand of the chosen decomposition of $\Lambda$. In particular
\[
 \bpos(V)=\bpos(X_d)-r,\qquad b^-(V)=b^-(X_d).
\]
\end{prop}

\begin{proof}
Intersection in $V$ agrees with intersection of the pushed-forward classes in $X_d$ by choosing representatives supported in the interior and taking transverse perturbations there. The image of $H_2(V)$ is $\ker I$. In the $i$th designated plane the relation $v\cdot x_i=0$ cuts out the primitive line generated by $e_i-q_i f_i$. Its square is $-2q_i$. The remaining summand of $\Lambda$ is unimodular. Thus the restriction to $\ker I$ is nonsingular over $\Q$, which identifies the radical integrally and gives the formula for the indices.
\end{proof}

The two ranks in Proposition~\ref{prop:lattice} need not both be positive. For example, when $d=4$ and $r=3$ the positive index of the exterior is zero. The indices used in the curvature argument are those of the two sides of a separator in the closed ambient manifold. Each side contains a cap. Confusing the exterior with either side would give a spurious requirement on the degree $d$.

\section[Changing a half]{Changing one boundary component inside the ambient space}
\label{sec:local}

A boundary connected sum $W\bj B$ here joins two previously separate connected manifolds along specified boundary three-balls. Equivalently attach a four-dimensional one-handle between those balls, respecting orientations. Rounding corners is understood in all gluing descriptions. We use the basic collar, handle and isotopy extension theorems in \cite{Hirsch,GS,MilnorHandles}.

\begin{lem}[Three consequences of boundary sum]\label{lem:sum}
Suppose $B$ has connected nonempty boundary and the attaching ball of $W$ lies on $Y\subset\bd W$. Then
\begin{enumerate}
\item $Y$ changes to $Y\#\bd B$, while all other components stay unchanged.
\item $W\bj B$ is homotopy equivalent to $W\vee B$. If both summands are spin, so is the result.
\item As a manifold with reflection, $\DD(W\bj B)$ is obtained by connected sum of the two doubles at fixed points, with the local reflection charts matched. In particular
\[
 \DD(W\bj B)\cong\DD W\#\DD B.
\]
\end{enumerate}
\end{lem}

\begin{proof}
The side of the one-handle joins the punctured boundary components by $S^2\times I$. This is exactly the three-dimensional connected sum. Up to homotopy the one-handle connects two spaces by an interval. Collapsing the interval gives the wedge description. On the attaching three-balls the spin structures agree after choosing the oriented gluing, since a ball has a unique spin structure up to isomorphism. The product spin structure on the handle therefore gives an extension.

For the last assertion use half-ball charts with flat faces on the boundary. Remove small open half-balls and join the hemispherical faces by a product cylinder. Upon doubling, the two hemispheres at each end give a three-sphere. The cylinder becomes $S^3\times I$ and the reflection acts on the sphere by the usual linear reflection in its equator. Choose the orientation-reversing gluing on the sphere to be a tangential coordinate reflection, commuting with reflection in the normal coordinate. This describes the ordinary oriented connected sum and identifies the exchange of halves on it. The construction is smooth in signed collar coordinates.
\end{proof}

There are two different sums in the next lemma. One is a connected sum of ambient four-manifolds. The other is the boundary sum of the regions on each side of an embedded separating three-manifold.

\begin{lem}[Keeping the ambient space]\label{lem:ambient}
Suppose $W$ and the caps $C_i$ in $X$ satisfy Proposition~\ref{prop:ob}. Suppose there is a smooth decomposition
\[
 S^4=B\cup_Z E,\qquad Z=\bd B=-\bd E
\]
into connected pieces with connected common boundary. At any chosen $Y_i$ one can realize $W\bj B$ inside a manifold orientation-preservingly diffeomorphic to $X$. The new complementary cap there is $C_i\bj E$. The original positive surfaces can be kept in the interiors of the same caps. In particular $\PP(W\bj B)$ fails.
\end{lem}

\begin{proof}
Choose a chart at a point of $Y_i$ and a chart at a point of $Z$ so that both seams become the coordinate plane $u_4=0$. Send the half $W$ and the half $B$ to the positive side in their respective charts. Choose oriented coordinates, reversing one tangential coordinate first if necessary. Take the ambient connected sum using small round balls in the charts and a gluing that reverses one tangential coordinate and preserves the sign of $u_4$. The neck has an equator cylinder, separating it into the two connecting pieces. The positive sides become $W\bj B$, the negative sides $C_i\bj E$. This operation is supported away from the stored surfaces and all other seams.

The ambient space is $X\#S^4$ with the usual chart gluing. It is diffeomorphic to $X$ by an orientation-preserving diffeomorphism, and hence admits the pulled-back symplectic form. Only the whole sphere summand is discarded in this identification. The pieces $B,E$ may both have complicated boundaries. We never require that a general embedded three-sphere in a four-sphere bound a standard smooth ball. Apply Proposition~\ref{prop:ob} to the new complement.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\foreach \x/\a/\b in {0/W/C_i,3/B/E}{
 \fill[snow] (\x,0) -- ++(1,0) arc(0:180:1) -- cycle;
 \draw[ink,thick] (\x,0) circle(1);
 \draw[sea,thick] (\x-1,0)--(\x+1,0);
 \node at (\x,.43) {$\a$};
 \node at (\x,-.43) {$\b$};
}
\draw[ink,->,thick](4.3,0)--(5.35,0);
\begin{scope}[xshift=7cm]
\fill[snow](-1,0) arc(180:40:1) -- (2.234,.643) arc(140:0:1) -- cycle;
\draw[ink,thick] (.766,.643) arc(40:320:1) -- (2.234,-.643) arc(220:500:1) --cycle;
\draw[sea,thick] (-1,0)--(4,0);
\node at (1.5,.34) {$W\bj B$};
\node at (1.5,-.34) {$C_i\bj E$};
\end{scope}
\end{tikzpicture}
\caption{Connected sum at a seam point. The picture shows just one cap. The common dividing line represents a hypersurface. The sum on the upper side determines the new half, while the lower side still contains the original positive class.}
\end{figure}

The two lemmas serve different purposes. Lemma~\ref{lem:ambient} takes place in $X$ and preserves the argument against positive scalar curvature on the half. Lemma~\ref{lem:sum} takes place in the doubles and identifies the closed manifold on which the new involution acts. The complementary region $E$ in the ambient sphere need not be a second copy of $B$.

\section[Two local operations]{Drilling and contractible summands}
\label{sec:ops}

\subsection{Stabilization by a boundary operation}

Take $B_0=S^2\times D^2$. The identity
\[
 \bd(D^3\times D^2)=(S^2\times D^2)\cup_{S^2\times S^1}
 (D^3\times S^1)
\]
after smoothing gives the required ambient sphere. In contrast, the double of $B_0$ over the identity of its own boundary is $H=\HH$, by doubling each disk. The product spin structure exists because the oriented sphere has even Euler number. The boundary has first homology $\Z$.

There is a useful description in $W$ itself, as in Liu's use of drilling \cite{Liu}. Choose a small boundary chart containing a four-ball joined to the remaining half along a three-ball. Use $I\times D^3$ as the model for this small ball, with the attaching three-ball in the side away from $I\times\{0\}$. The ends of that arc lie on the exposed boundary. Delete an open product neighborhood of the arc. The part left over in the ball is
\[
 I\times (D^3\setminus\inte D^3_\epsilon)
 \ \cong\ I\times S^2\times I .
\]
After smoothing, it is $B_0$ with the specified attaching ball. Thus a boundary-parallel drilling makes exactly the first change of the table in Section~\ref{sec:main}. The complementary cap acquires a one-handle. This description chooses trivial arcs from the start and requires no classification of arcs with prescribed endpoints.

\begin{cor}\label{cor:drill}
For $\jj\in\N^r$, make $j_i$ boundary sums with $B_0$ at $Y_i$ and call the resulting half $V_{\jj}$. Write $j=\sum_i j_i$. Then
\begin{align}
 \pi_1 V_{\jj}&=1,\qquad w_2(V_{\jj})=0,\qquad
 \PP(V_{\jj})\ \text{fails},\label{eq:drill}\\
 \DD V_{\jj}&\cong \DD V\#\left(\mathop{\#}^{j} H\right),\label{eq:dj}\\
 \bd_i V_{\jj}&\cong Y_i\#\left(\mathop{\#}^{j_i}(S^1\times S^2)\right)
 \quad\text{up to orientation}.\label{eq:yd}
\end{align}
\end{cor}

\begin{proof}
Apply Lemmas~\ref{lem:sum} and \ref{lem:ambient} at each step. Each component remains connected. Every operation preserves the surface in the cap, so there is no bound on the number of steps that can be made. The wedge formula gives simple connectivity. Restriction from the spin ambient manifold gives the asserted spin property.
\end{proof}

\subsection{A summand with standard double and nontrivial boundary}

We need a smooth compact contractible four-manifold $B$ with
\begin{equation}\label{eq:mazur}
 \pi_1(\bd B)\ne1,\qquad \DD B\cong S^4 .
\end{equation}
Mazur's construction \cite{Mazur} gives this situation. We recall a verification of the smooth double in the one-handle presentation to specify exactly which smooth fact is used. For a concrete choice take $W^+(0,0)$ of Akbulut and Kirby \cite[Theorem 2]{AK}. It has one handle in each of indices zero, one and two, with the two-handle going algebraically once through the one-handle. Its boundary, up to orientation, is the Brieskorn sphere $\Sigma(2,5,7)$.

The attaching word is a generator of the infinite cyclic group of the one-handlebody, so the two-handle kills the fundamental group. The positive-dimensional cellular chain complex consists of $\Z\to\Z$ with differential $\pm1$. The resulting simply connected acyclic manifold is contractible by the Hurewicz and Whitehead theorems \cite{Hatcher}. Its boundary is an integral homology sphere by the exact sequence of the pair and duality. The boundary is not simply connected: the Seifert fibration of this Brieskorn sphere projects its fundamental group onto the triangle group with orders $2,5,7$ \cite{Brieskorn,Scott}. The latter has a hyperbolic triangle realization since $1/2+1/5+1/7<1$.

\begin{lem}\label{lem:maz}
If $B$ is built from a single zero-handle, one one-handle and one two-handle whose attaching circle represents a generator of the one-handlebody group, then the rounded product $B\times I$ is diffeomorphic to $D^5$. In particular $\DD B$ is diffeomorphic to the standard smooth $S^4$.
\end{lem}

\begin{proof}
Cross the handle presentation with an interval. After smoothing, each handle has the same index and one extra normal coordinate. The five-dimensional one-handlebody is $S^1\times D^4$. The attaching circle in its boundary $S^1\times S^3$ is freely homotopic, up to choice of orientation, to $S^1\times\{p\}$. In this boundary dimension the two circles are isotopic.

Here are the general position details. Start with a smooth homotopy constant in the parameter near the ends. A relative generic perturbation makes the derivative in the circle direction nonzero everywhere, because vanishing has codimension four on a two-dimensional parameter domain. For two distinct circle parameters and the same time, coincidence of images has codimension four on a three-dimensional parameter domain. Parametric transversality away from the diagonal therefore avoids all coincidences. One may exhaust the complement of the diagonal by compact sets, or use the uniform local injectivity of an immersion family on a compact parameter interval. This yields a smooth isotopy of the circles with the prescribed endpoints. Extend it to the boundary and then into a collar \cite{Hirsch}. Carry the attaching framing along the isotopy.

The product circle meets a belt sphere $\{z\}\times S^3$ of the one-handle once transversely. The smooth handle cancellation theorem \cite{MilnorHandles,GS} cancels the pair. Its hypothesis is the geometric single intersection, so no separate choice between the possible transported framings is required. The remaining zero-handle is a five-ball. The boundary of the rounded product is the identity double, as follows from its two ends joined by $\bd B\times I$.
\end{proof}

In this use of the product there is a dimension gain. The attaching circle was initially a knot in a three-dimensional boundary. The isotopy is made in a four-dimensional boundary. An attempt to cancel the two handles of $B$ itself by the same argument would incorrectly force its boundary to be a three-sphere.

\subsection{Changing a single fixed component at fixed double}

Let $Z=\bd B$. The decomposition of the standard sphere in \eqref{eq:mazur} has $E=-B$ in Lemma~\ref{lem:ambient}. For $\aaA=(a_1,\ldots,a_r)\in\N^r$, attach $a_i$ copies of $B$ to the $i$th component of $V_{\jj}$ and denote the result by $W_{\jj,\aaA}$. All sums use the component already carrying the indicated label. Equations \eqref{eq:dj} and \eqref{eq:yd} now give
\begin{align}
 \DD W_{\jj,\aaA}&\cong \DD V\#\left(\mathop{\#}^{j}H\right),
 \label{eq:fixed}\\
 \bd_i W_{\jj,\aaA}&\cong Y_i
 \#\left(\mathop{\#}^{j_i}(S^1\times S^2)\right)
 \#\left(\mathop{\#}^{a_i}Z\right) .\label{eq:decor}
\end{align}
For the boundary formula choose orientations consistently on the initial components and the copies of $Z$. Only the unoriented conclusion will be needed. Since a wedge with a contractible summand is homotopy equivalent to the original space, the homotopy type of $W_{\jj,\aaA}$ is independent of $\aaA$. Each such half is spin and simply connected. Its cap on the other side of each changed component contains the old positive surface. Thus
\begin{equation}\label{eq:no}
 \PP(W_{\jj,\aaA})\ \text{fails for all }\jj,\aaA .
\end{equation}

There is a useful distinction between the two operations. The first adds a generator to the free part of $H_1$ of the corresponding seam and contributes a hyperbolic pair to $H_2$ of the double. The second adds no homology to the seam but changes its fundamental group by free product with a nontrivial group. We exploit the latter change through prime decomposition rather than by solving an isomorphism problem for presentations.

\section[Stable identification]{The smooth type of the stabilized double}
\label{sec:stable}

We need to recognize $\DD V\#(\#^j H)$ as a standard smooth manifold for every sufficiently large $j$. An intersection-form calculation alone would be insufficient. The fundamental group is generally nontrivial, and the conclusion we need is a diffeomorphism.

\subsection{The graph of the two halves}

\begin{lem}\label{lem:pi}
Let $A$ be a compact connected smooth simply connected four-manifold whose boundary consists of $r\ge1$ connected components. Then $\pi_1(\DD A)$ is free of rank $r-1$. The map to a graph with two vertices and $r$ parallel edges obtained by collapsing the halves away from open collars and projecting the collars to intervals induces an isomorphism on fundamental groups.
\end{lem}

\begin{proof}
Thicken the two copies a little across the seam to get a cover by two simply connected open sets with $r$ connected overlap components. Choose one basepoint in each overlap component. The fundamental groupoid on these basepoints for each of the two open sets has exactly one arrow between each ordered pair. All loops in each overlap component map to identity arrows. The groupoid van Kampen theorem \cite{Brown} therefore computes the same groupoid as for the cover of the graph by the two thickened stars with basepoints in the middle of the edges. Projection itself implements this isomorphism. Contracting one edge of the graph gives a bouquet of $r-1$ circles.
\end{proof}

Concretely, fix an edge $e_1$ and orient each $e_i$ from the first vertex to the second. At the midpoint of $e_1$ take a path to the first vertex, traverse $e_i$, and return along the second half of $e_1$. For $2\le i\le r$ these loops form a free basis. Reflection interchanges the endpoints of each edge. With this basepoint it sends each of these generators to its inverse. On a nonabelian free group this automorphism acts by the indicated substitution on words, preserving their order.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,scale=1.07]
\node[circle,fill=ink,inner sep=2pt,label=left:{$A$}] (a) at (-2.1,0) {};
\node[circle,fill=ink,inner sep=2pt,label=right:{$-A$}] (b) at (2.1,0) {};
\draw[thick,sea] (a) .. controls (-1.1,1.6) and (1.1,1.6) .. (b);
\draw[thick,sea] (a) -- (b);
\draw[thick,sea] (a) .. controls (-1.1,-1.6) and (1.1,-1.6) .. (b);
\draw[dashed,ink] (0,-1.62)--(0,1.62);
\foreach \y in {-1.2,0,1.2}{\fill[ink] (0,\y) circle(1.65pt);}
\node at (.61,1.49) {$e_2$};
\node at (.61,.25) {$e_1$};
\node at (.61,-1.49) {$e_3$};
\end{tikzpicture}
\caption{The graph when $r=3$. Each edge corresponds to one entire boundary component. The involution reverses each edge and fixes its midpoint. The graph captures the fundamental group even when the seam groups are large.}
\end{figure}

\subsection{The spin bordism class}

Set $F=F_{r-1}$ and take $BF=\bigvee^{r-1} S^1$. Its universal cover is a tree. A map to this space inducing a fundamental group isomorphism classifies the universal covering, up to the chosen identification of groups.

\begin{lem}\label{lem:bord}
If $A$ in Lemma~\ref{lem:pi} is spin, then $\DD A$ admits a spin structure for which the class in $\Omega^{\rm Spin}_4(BF)$ of its classifying map is zero.
\end{lem}

\begin{proof}
Choose the spin structure on the boundary of the rounded spin product $A\times I$. This boundary identifies with $\DD A$ by inserting a collar between its halves. Its ordinary spin bordism class is zero.

For the space $BF$, the basepoint splitting, finite wedge axiom and suspension isomorphism in spin bordism yield
\begin{equation}\label{eq:bord}
 \Omega^{\rm Spin}_4(BF)\cong
 \Omega^{\rm Spin}_4(\mathrm{pt})\oplus
 \bigoplus_{i=2}^r\Omega^{\rm Spin}_3(\mathrm{pt}).
\end{equation}
The group in dimension three is zero \cite{Stong,ABP}. Equivalently, every closed spin three-manifold bounds with the given spin structure. In \eqref{eq:bord}, forgetting the map is projection to the first summand, hence an isomorphism. This proves the assertion.
\end{proof}

We do not extend the classifying map over $A\times I$. Indeed for $r>1$ this would be impossible since that product is simply connected. The point of \eqref{eq:bord} is that a possibly different spin nullbordism with a map to $BF$ exists. One can read the additional summands geometrically by making a map to the graph transverse to regular points of the circles. Their inverse images are spin three-manifolds. It is the vanishing of their bordism classes, rather than their fundamental groups, that matters.

\subsection{Using the normal one-type}

We recall the precise stable classification input in the version needed here. Two closed smooth oriented spin four-manifolds with the same finitely presented fundamental group $\pi$ and zero spin bordism classes over $B\pi$ for chosen classifying maps and spin structures become diffeomorphic after taking connected sums with possibly different numbers of copies of $H$. This is a special case of Kreck's classification \cite[Theorem C]{Kreck} as expressed in \cite[Theorem 2.3 and Lemma 2.4]{KPT}. The normal one-type is the map
\[
 B\pi\times B\mathrm{Spin}\longrightarrow B\mathrm{SO}
\]
given by projection and the usual structure map. In particular there is no twisting by a nonzero class on $B\pi$ in our situation.

To check the normal smoothing condition, use the product of the classifying map of the universal cover and the spin lift of the stable normal bundle. It induces an isomorphism on $\pi_1$. The target has zero $\pi_2$, so the required surjectivity in degree two holds. The bordism group for this normal type is the spin bordism group with reference map to $B\pi$. A choice of identification of the group or of the normal data can introduce an automorphism in the description of the classification set. A zero class suffices independently of this ambiguity.

\begin{prop}\label{prop:stable}
For any $A$ as in Lemma~\ref{lem:bord} there is $a\ge0$ such that for every $j\ge a$
\[
 \DD A\#\left(\mathop{\#}^{j}H\right)
 \ \cong\ M_{r,b_2(A)+j}.
\]
\end{prop}

\begin{proof}
The model $M_{r,0}$ has free fundamental group $F$ and bounds a five-dimensional one-handlebody with $r-1$ one-handles. This handlebody admits a spin structure, for it retracts to a graph and is orientable. The induced spin class of the boundary over $BF$ vanishes by \eqref{eq:bord}. By Lemmas~\ref{lem:pi} and \ref{lem:bord} the comparison with $\DD A$ satisfies the stated classification theorem. There are $a,b\ge0$ with
\begin{equation}\label{eq:stab}
 \DD A\#\left(\mathop{\#}^a H\right)\cong M_{r,b}.
\end{equation}
We compute the difference $b-a$.

The exact sequence for $(A,\bd A)$ and duality give $b_3(A)=r-1$. Indeed, $H_4(A,\bd A;\Q)\to H_3(\bd A;\Q)$ has image the line of the total boundary, and $H_3(A,\bd A;\Q)=H^1(A;\Q)=0$. Since $H_4(A)=0$,
\[
 \chi(A)=2-r+b_2(A),\qquad
 \chi(\DD A)=2\chi(A)=4-2r+2b_2(A).
\]
The equality for the double uses $\chi(\bd A)=0$. Also $\chi(M_{r,b})=4-2r+2b$. Each summand $H$ increases the Euler characteristic by two. Thus \eqref{eq:stab} gives $b=b_2(A)+a$. Taking the connected sum of both sides with $j-a$ further copies of $H$ proves the claim.
\end{proof}

\subsection{Where the positive metric comes from}

For all $r\ge2$, $m\ge0$, the standard products on $S^1\times S^3$ and $S^2\times S^2$ have positive scalar curvature. Scalar curvature adds for Riemannian products, the circle contributes zero, and the round spheres of dimensions two and three contribute positive constants. The connected sum theorem of Gromov and Lawson \cite{GL} gives a positive-scalar-curvature metric on $M_{r,m}$. The diffeomorphism in Proposition~\ref{prop:stable} transfers that metric to each stabilized double.

This argument places a metric only after the stabilization has been made. Removing a copy of $H$ from both sides of \eqref{eq:stab} is not an available cancellation theorem. The reason to implement every stabilization by a boundary operation before seeking the metric is that \eqref{eq:no} applies to the actual half of each stabilized double.

\section[Distinguishing actions]{Distinguishing the actions on one manifold}
\label{sec:actions}

Take $q_i=i$ from now on. Let $a$ be the stabilization number given by Proposition~\ref{prop:stable} for $V$. Set $c_r=m_0+a$, where $m_0$ is given by \eqref{eq:m0}. If $m\ge c_r$, fix $j=m-m_0$. For every $\jj$ with total $j$ and every $\aaA\in\N^r$, equation \eqref{eq:fixed} and Proposition~\ref{prop:stable} identify the double of $W_{\jj,\aaA}$ with $M_{r,m}$. Carrying reflection across a diffeomorphism gives an involution on that model. Different choices of identification yield smoothly conjugate involutions.

\subsection{A conjugacy invariant}

For a connected closed oriented three-manifold $Y$ let $\ell(Y)$ be the number of nontrivial prime factors in its connected sum decomposition, counted with multiplicity and with $\ell(S^3)=0$. The existence and uniqueness of prime decomposition \cite{MilnorPrime,Hempel} make $\ell$ an invariant under homeomorphisms including orientation reversal. It is additive under connected sum. In particular $\ell(S^1\times S^2)=1$. Set
\[
 p=\ell(Z),\qquad d_i=\ell(Y_i).
\]
Since $\pi_1Z\ne1$, we have $p>0$. No prime decomposition of the initial $Y_i$ has to be computed.

\begin{lem}\label{lem:recover}
The unoriented homeomorphism type of the disjoint union $\bd W_{\jj,\aaA}$ determines both vectors $\jj$ and $\aaA$ for the fixed initial construction.
\end{lem}

\begin{proof}
For its $i$th component, \eqref{eq:seamhom}, \eqref{eq:decor} and the integral homology sphere property of $Z$ give
\begin{equation}\label{eq:obs}
 \begin{aligned}
 |\tor H_1(\bd_i W_{\jj,\aaA};\Z)|&=2i,\\
 b_1(\bd_i W_{\jj,\aaA})&=2g_i+j_i,\\
 \ell(\bd_i W_{\jj,\aaA})&=d_i+j_i+p a_i.
 \end{aligned}
\end{equation}
The torsion order specifies $i$ uniquely. With this label, subtracting $2g_i$ from the second line recovers $j_i$. Subtracting $d_i+j_i$ from the third and dividing by $p$ recovers $a_i$. Thus even a homeomorphism permuting the connected components cannot identify two different parameter pairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:labels}]
Every parameter pair gives a reflection on the same closed manifold for the fixed $m$. Conjugacy by a homeomorphism restricts to a homeomorphism of the fixed sets, so Lemma~\ref{lem:recover} distinguishes all the pairs. Formula \eqref{eq:obs} gives \eqref{eq:data}. Weak compositions of $j$ into $r$ parts are counted by selecting $r-1$ separator positions in $j+r-1$ positions. For each composition varying just $a_1$ gives infinitely many pairwise distinct fixed sets without changing the first two lines of \eqref{eq:obs}. This proves the stated lower bound and infinitude.
\end{proof}

\subsection{Localizing the change on the double}

The preceding argument allowed independent diffeomorphisms to the closed model. We next arrange them compatibly. The topological isotopy assertion needs agreement on the complement of one ball, and arbitrary identifications need not have that property.

\begin{lem}\label{lem:localize}
Let $A$ be a smooth compact connected four-manifold with nonempty boundary, and let $B'$ be a smooth compact connected four-manifold with connected boundary and $\DD B'\cong S^4$. Fix a small reflection-invariant coordinate ball $D$ centered on the seam of $\DD A$. The reflection of $\DD(A\bj B')$ can be transported to a smooth reflection of $\DD A$ agreeing with $\rho_A$ outside $\inte D$. The transported map is topologically isotopic to $\rho_A$ relative to the complement of $\inte D$.
\end{lem}

\begin{proof}
Use the connected sum description of Lemma~\ref{lem:sum} with the removed ball of $\DD A$ strictly inside $D$. On the other double remove a small reflected coordinate ball centered on its seam. After choosing a diffeomorphism $\DD B'\cong S^4$, this is the image of a parametrized smooth disk in $S^4$. Its parametrization can be carried by ambient isotopy to a standard one with matching orientation. This is the disk theorem \cite{Palais,Hirsch}. Equivalently one first shrinks the disk in its own chart, straightens the resulting small embedding to the derivative in a target chart, and moves the chart and oriented frame to the chosen ones. Isotopy extension realizes this deformation by ambient diffeomorphisms.

The remaining punctured sphere with its prescribed boundary coordinates is therefore a standard disk with the usual connected sum boundary identification. The linear gluing used in Lemma~\ref{lem:sum} extends across a disk. After inserting the neck by radial coordinates this supplies a diffeomorphism to $\DD A$ equal to the original identification off the sum region. Collars can be matched before gluing. In particular the transported involution $\rho'$ agrees with $\rho_A$ on a neighborhood of $\DD A\setminus\inte D$. There is no claim of equivariance of the diffeomorphism on the replacement disk.

Now $h=\rho'\rho_A^{-1}$ is the identity off $\inte D$ and maps $D$ to itself. In unit ball coordinates define, for $0<t\le1$,
\[
 h_t(x)=
 \begin{cases}
 t h(x/t),& |x|\le t,\\
 x,& |x|\ge t.
 \end{cases}
\]
The two definitions agree along $|x|=t$. Each map has the inverse obtained by the same formula with $h^{-1}$. At $t=0$ take the identity. Both the maps and their inverses converge uniformly to the identity there, since the displacement is bounded by $2t$. Extending by identity gives the Alexander isotopy \cite{Alexander}. Compose with $\rho_A$ to obtain the required path of homeomorphisms.
\end{proof}

Only the specified small chart ball in the standard sphere is straightened in this proof. The fixed set inside its complement can be complicated. Nor does the scaling formula at $t=0$ produce a path continuous in the smooth topology.

\begin{proof}[Proof of Theorem~\ref{th:many}]
Fix $r,m$ and any one composition $\jj$ as above. Put $A=V_{\jj}$ and let $a_1=n$, $a_i=0$ for $i>1$. For $n>0$ form $B'$ as a boundary connected sum of $n$ copies of $B$. Its boundary is connected and $\DD B'\cong S^4$ by Lemmas~\ref{lem:sum} and \ref{lem:maz}. In Lemma~\ref{lem:ambient} use the decomposition of $\DD B'$ into its halves in a single step. This gives \eqref{eq:no} directly for the one-step choice. Its fixed components are precisely \eqref{eq:decor}.

Choose a fixed model identification $\DD A\cong M_{r,m}$. Apply Lemma~\ref{lem:localize} in one fixed ball on the first seam for every $n>0$. Include $n=0$ by using $\rho_A$ itself. Lemma~\ref{lem:recover} shows that the resulting reflections are pairwise topologically nonconjugate. Their underlying maps are topologically isotopic relative to the complement of that ball. Their halves are homotopy equivalent to $A$, and the integral homology of each fixed component agrees with that for $n=0$ by \eqref{eq:obs} and orientable three-dimensional duality.

It remains to check the metric assertion for these maps. If a reflection were an isometry of a positive-scalar-curvature metric, a geodesic initially tangent to the fixed hypersurface would be fixed by uniqueness of geodesics. The fixed hypersurface would be totally geodesic. The restricted metric on a closed half would then have positive scalar curvature and zero boundary mean curvature, contradicting \eqref{eq:no}. The closed model admits positive scalar curvature by Section~\ref{sec:stable}. This proves all three assertions.
\end{proof}

\section[Further consequences]{Further consequences and examples}
\label{sec:extra}

\subsection{Two components on a quartic}

For $r=2$ use $X_4$ and squares $2$ and $4$. With $G=g_1+g_2$ the formula $b_2(X_4)=22$ gives $m_0=20+2G$. Thus for some $a$ the closed manifold
\[
 (S^1\times S^3)\#\left(\mathop{\#}^m(S^2\times S^2)\right),
 \qquad m\ge20+2G+a,
\]
has at least $m-19-2G$ different fixed-component homology lists among the obstructed reflections. For $0\le k\le m-20-2G$ the two first homology groups are
\[
 \Z^{2g_1+k}\oplus\Z/2,\qquad
 \Z^{2g_2+m-20-2G-k}\oplus\Z/4 .
\]
There is no division by two for exchanging the two components. Their torsion orders prevent an exchange. Each value of $k$ admits infinitely many topological conjugacy classes by varying the number of Mazur summands. The two ingredients behind these counts have different costs. Raising $k$ while holding $m$ fixed moves one drilling from one component to the other. A Mazur summand increases neither free rank.

\subsection{Prescribing several different torsion lists}

The construction of Section~\ref{sec:classes} allowed different choices of the positive squares. This allows several independent sets of examples to be put on the same manifold, at the price of a new lower bound for $m$.

\begin{cor}
Let $r\ge2$ and let $\mathcal Q$ be a finite nonempty collection of distinct strictly increasing $r$-tuples of positive integers. For all sufficiently large $m$ the manifold $M_{r,m}$ has, for every $q\in\mathcal Q$, infinitely many pairwise topologically nonconjugate obstructed reflections with fixed-component torsion orders $2q_1,\ldots,2q_r$. The families for different $q$ are disjoint up to conjugacy.
\end{cor}

\begin{proof}
For each $q$ use the same degree $d$ but the classes $e_i+q_i f_i$. Their duality and positivity suffice for the construction. The numbers $g_i,m_0,a$ may depend on $q$. Choose $m$ at least the largest of the finitely many $m_0(q)+a(q)$. Within each tuple the strict inequalities give labels as in Lemma~\ref{lem:recover}. Across tuples the unordered torsion lists already distinguish the fixed sets.
\end{proof}

\subsection{The action on middle homology}

The fixed-component distinction can be compared with an invariant of the whole closed manifold. For any of our marked doubles write $L=H_2(M_{r,m};\Z)$, let $Q$ be its intersection form, and put
\[
 L^\pm=\{v\in L:\rho_*v=\pm v\}.
\]
The group $L$ is free of rank $2m$ and $Q$ is a sum of $m$ hyperbolic planes by the connected sum description.

\begin{prop}\label{prop:action}
Each $L^\pm$ is a primitive isotropic sublattice of rank $m$. The group $L/(L^++L^-)$ is killed by two. On first and third integral homology the actions are respectively $-1$ and $+1$.
\end{prop}
\begin{proof}
The reflection reverses orientation, hence
\[
 Q(\rho_*v,\rho_*w)=-Q(v,w).
\]
Taking $v,w$ in a common eigenspace proves isotropy. Each lattice is the kernel of an endomorphism of a free abelian group, so its quotient is torsion free. Over $\Q$ the operator splits into the two eigenspaces since its square is one. A totally isotropic subspace of a nondegenerate space of dimension $2m$ has dimension at most $m$ by inclusion in its orthogonal complement. The dimensions must therefore both be $m$. For integral $v$ the equality
\[
 2v=(v+\rho_*v)+(v-\rho_*v)
\]
gives the exponent claim. The graph in Lemma~\ref{lem:pi} gives $-1$ on $H_1$. The integral intersection pairing of $H_1$ with $H_3$ is perfect and changes sign under $\rho$, so $\rho_*$ is $+1$ on $H_3$.
\end{proof}

In particular the rational character on homology is independent of all the parameters once $r,m$ are fixed. For the infinite family in one ball, isotopy shows agreement of the actual integral homology maps under the chosen identifications, a stronger assertion than agreement of characters. The fundamental group action can also be kept literally unchanged. Choose a basepoint outside the ball on the seam and represent loops away from its interior. Removing an open chart ball in dimension four does not change the fundamental group by van Kampen.

\subsection{The geometry of a prescribed seam}

There is an obstruction even when no isometry is required. Let $Y$ denote the union of the fixed components of one of our involutions. In a metric on the double use the outward normal of a specified half to take the mean curvature along $Y$.

\begin{cor}\label{cor:sign}
For every smooth positive-scalar-curvature metric on $M_{r,m}$, this mean curvature takes both a strictly positive and a strictly negative value on $Y$. In particular one cannot simultaneously make all these prescribed components minimal.
\end{cor}
\begin{proof}
If it were everywhere nonnegative the first half would satisfy $\PP$. If everywhere nonpositive the other half would satisfy $\PP$, because its outward normal is the negative of the first. Both halves are diffeomorphic to the same obstructed manifold.
\end{proof}

The sign conclusion is on the union. It does not place both signs on each individual component. It persists for every smooth image of the entire seam by pullback of the metric. The distinction between a single prescribed hypersurface and a whole prescribed separating union is relevant to the deformation questions in \cite{Frenck}.

\subsection{Limits of the construction}

The argument uses at least two boundary components to produce a nontrivial absolute three-cycle detected by a relative arc. For a simply connected compact half with connected boundary the calculation in Proposition~\ref{prop:stable} gives $H_3(A;\Z)=0$. The homological separator in Section~\ref{sec:barrier} is then unavailable. Our counterexamples answer the unrestricted doubling question but give no conclusion for simply connected spin halves with connected boundary.

\clearpage
\phantomsection

\end{document}